\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,booktabs,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{173B5D}
\definecolor{action}{HTML}{00685F}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=action,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction without Assuming an Infinite Orbit - A Sharp Boundary in Real Dimension Seven},pdfsubject={Covariance determinants and finite reversible orbits},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\HH}{\mathcal H}
\newcommand{\LT}{\mathsf{L}}
\title{\vspace{-1.6em}\bfseries Quantum Reconstruction without Assuming\\[.12em] an Infinite Orbit\\[.33em]
\large A sharp boundary in real dimension seven}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small Correspondence\enspace\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.2em}
\begin{abstract}
Let a single orbit under the closure of the reversible group on two
copies of a generating system contain every pure product. Which
correlations force this orbit to be infinite? We work in a
finite-dimensional causal operational theory with local equivalence.
In real state-span dimension four it suffices to find two orbit
states whose covariance matrices are invertible and have different
absolute determinants in common score bases. This condition is
equivalent to compatible complex quantum geometry, full closed cones
of completely positive maps and the full unitary conjugation group
in the reversible closure on the pair. A second test asks for a
nonzero two-by-two determinant for each choice of a score plane on
the first system and a nonconstant probe on the second. Through real
dimension six this test forces dimension four and the same quantum
conclusion. In dimension seven we construct a restricted classical theory
passing every such test on a 392-state orbit that contains all
196 pure products and omits some pure states of the pair. The construction works
on all tensor powers, including conditioning on arbitrarily many
outcomes. A separate four-dimensional example shows why even
arbitrarily large finite spanning lists of pure products cannot
replace coverage of all pure products.
\end{abstract}
{\small\noindent\textbf{Keywords}\enspace quantum reconstruction,
reversible dynamics, pure products, covariance, finite orbits\par}

\section{What can a single orbit certify?}\label{sec:intro}

Consider a device with two identical inputs. Prepare a pure state on
each side and apply reversible transformations. Suppose the resulting
orbit, allowing limits, contains every other pure product. A measured
correlation shows that the orbit leaves the set of products. It says
little by itself about how many states can be reached. For instance,
a finite stabilizer orbit can witness a nonzero covariance for every
pair of nonconstant local scores \cite[Sec.~5]{orbit}.

This paper asks how much more one must observe to force complex
quantum structure. Two answers use determinants of different sizes.
For a four-dimensional real state span, the first answer compares
two volumes in the three-dimensional spaces of centered scores. The
second answer applies in arbitrary dimension and asks a family of
questions, each about a two-by-two table. We determine the smallest
dimension in which a finite orbit can pass the entire family.

\paragraph{The existing infinite-orbit theorems.}
Theorems 1 and 2 of \cite{orbit} take an infinite orbit as a
hypothesis. The first uses covariance for every pair of nonconstant
scores. The second, in real dimension four, needs only one
nonproduct in the orbit. Our main task is to exclude finite orbits
from the observed determinants, or to construct a finite orbit where
exclusion fails.

\paragraph{Related approaches.}
Galley and Masanes \cite[Theorem~2]{galley} classify probabilistic
structures for a prescribed transitive dynamical structure. Here we
make no transitivity assumption on the entire pure-state set of
the pair or its higher powers. Al-Safi and Richens
\cite[Theorem~1]{alsafi} constrain reversible dynamics for maximal
tensor products of nonclassical dichotomic systems. We impose no
maximal tensor product and allow restricted sets of effects.

The interaction results of \cite{ball,local} start from Euclidean
balls or qubits as local systems and impose continuous dynamics.
Here the local cone is unknown and finite reversible groups
are allowed. Dmello et al.\ \cite{tele} use a finite collection
of two-body correlations with stability under repeated
teleportation. The finite comparisons here retain a global
hypothesis about the orbit of pure products.

The fixed-probe theorem of \cite[Theorem~1]{ranktest} uses the same
two-by-two determinant. It assumes transitivity on the pure states
of every type under the reversible closures. It tests a fixed
probe against a family in which every type occurs as a tensor
factor of some member. Witnesses can be marginals of pure states
on extensions. Here the only pair tested is the generator with
itself, and every witness must lie in one specified orbit. The
example in Section~\ref{sec:seven} fails pure-state transitivity
already on that pair.

The finite example uses probability arrays on a seven-element set.
Restricted classical preparations and affine reversible maps also
occur in epistemically restricted theories \cite{spekkens}. Our
construction uses orthogonal transformations over a finite field
and signed input and output orientations. The main consistency issue
is to determine the local state space after closing the experiments
under arbitrary conditioning.

\paragraph{Proof strategy.}
A finite orbit containing all pure products forces the local base
to be a polytope. Under a correlation hypothesis, some tensor
products of local scores then transform by permutations and phases.
Their labels form a vector space over a finite field. Up to dimension
six, resolving just the phases that enter a determinant is enough to
exhibit a failed test. At seven, a construction over the field of
seven elements produces a different outcome. We use an estimate on
intersecting families to control all conditional preparations and
a finite Fourier calculation to certify every determinant.

\section{Operational setting and statements}\label{sec:tests}
\subsection{Systems, experiments and products}
We use the following finite-dimensional causal framework
\cite[Appendix~A]{nak}. The state cone $C_X$ of a system $X$ is
closed, pointed and generating in the real vector space $V_X$.
The unique deterministic effect $u_X$ cuts out the compact base
$\Omega_X=\{v\in C_X:u_X(v)=1\}$. Every point of this base can be
prepared, also on composite systems. Pure states are the extreme
points $P_X=\ext\Omega_X$. The trivial system is allowed. Some
system admits a binary test that distinguishes two states perfectly.

Events are branches of finite instruments and act by positive
linear maps, with their output masses giving probabilities. The sum
of the branches is a channel, preserving normalization. A reversible
channel has a physical two-sided channel inverse. Effects are events
with trivial output and separate states. We assume sequential and
parallel composition, discarding, arbitrary finite classical
randomization, coarse-graining and control conditioned on earlier
outcomes. Composition is bilinear on event spans and respects
interchange, including with arbitrary references. Independent
preparations and tests have factorizing probabilities,
$u_{XY}=u_X\otimes u_Y$, and permutations and regroupings are
natural reversible identifications. Equality of events means
agreement in all circuits.

\paragraph{Local equivalence $\LT$.}
Channels agreeing on all isolated input and output statistics agree
also with any reference present. This implies local tomography
\cite[Appendix~B.1]{nak}. For clarity, randomize a finite spanning
family of binary tests and keep the chosen label to obtain a
measurement $(e_j)$ spanning $V_X^*$. For an interior normalized
state $\omega$ write
\[
 I_X-\omega u_X=\sum_j v_j e_j,\qquad u_X v_j=0.
\]
Measuring and preparing $\omega+t v_j$ for small $t>0$ agrees on
isolated inputs with $(1-t)\omega u_X+t I_X$. Apply $\LT$ to
a state $z$ on $XY$ and cancel the common terms. Then
\[
 z=\omega\otimes z_Y+\sum_j v_j\otimes(e_j\otimes I_Y)z .
\]
Thus products span. Products of basis states are linearly
independent by testing with spanning product effects. We may
identify $V_{XY}=V_X\otimes_{\R}V_Y$, and all events act with a
reference by ordinary tensor extension. A pure marginal forces
a product, since every measurement on the opposite side splits
that marginal into proportional substates. Taking marginals in
a convex decomposition now proves purity of pure products.

\paragraph{The generator and the two closures.}
A nontrivial system $A$ is a generator if for each $X$ there is
a complementary type $Y$ and a reversible identification
$XY\simeq A^j$ for some finite $j$. Write
\[
 F=V_A,\qquad n=\dim_{\R}F>1,\qquad u=u_A .
\]
In particular, $n$ includes the normalization coordinate.
Write $R_X$ for the closure of the reversible channels on $X$
and $\mathcal Q(X,Y)$ for the closed cone generated by physical
events from $X$ to $Y$. Closures are in the ordinary topology of
finite-dimensional linear maps. Base automorphisms and their
inverses are uniformly bounded on a basis of states, so $R_X$ is
a compact group preserving purity. Compositions and placements of
limits belong to the corresponding closures.

For the reconstruction results we assume $\LT$, take $A$ to be
a nontrivial generator, and fix one orbit $\mathcal O$ satisfying
\begin{equation}\label{eq:cover}
  \mathcal O=R_{A^2}(p\otimes q),\qquad
  p,q\in P_A,\qquad
  \{v\otimes w:v,w\in P_A\}\subseteq\mathcal O .
\end{equation}
This condition implies that $\mathcal O$ spans $F\otimes F$.
It is imposed on the generator alone. The apparatus must still
compose consistently at every finite width. Generation enters when
one passes from the registers $A^j$ to all types. For example,
one may adjoin a classical bit to ordinary qubit registers in the
theory of direct sums of matrix algebras without changing the
qubit data \cite[Sec.~5]{orbit}. The bit has state-span dimension
two and cannot be a full complex matrix system.

\subsection{Two determinant tests}
A score is a real linear functional, accessible as a linear
combination of outcome probabilities. For $z\in\Omega_{A^2}$ with
marginals $z_1,z_2$, define
\[
 C_z(f,g)=(f\otimes g)z-f(z_1)g(z_2).
\]
This is a bilinear form on two copies of $F^*/\R u$. Let $K_z$
be its matrix in bases chosen once for the two ports.

\paragraph{Two covariance volumes.}
For $n=4$ ask for $z,z'\in\mathcal O$ such that
\begin{equation}\label{eq:covtest}
              0<|\det K_z|<|\det K_{z'}| .
\end{equation}
Both matrices are three by three. A common change of bases
multiplies the two absolute determinants by the same positive
number. Neither a reference state for centering nor an absolute
volume calibration is needed.

\paragraph{Relation to two-qubit correlation measures.}
In Pauli coordinates with local means $r,s$ and joint matrix $T$,
the Schur complement gives
\[
 \Theta=\begin{pmatrix}1&s^{\mathsf T}\\ r&T\end{pmatrix},
 \qquad \det\Theta=\det(T-rs^{\mathsf T})=\det K_z .
\]
Thus $|\det K_z|^{1/4}$ is the two-qubit quantity called
\emph{obesity} by Milne et al.\ \cite[Sec.~5.2]{milne}.
The signed correlation determinant is studied by James
\cite{james}. In our Pauli normalization $\det K_z$ equals
minus the fourth power of concurrence for pure two-qubit states,
as is also seen in Section~\ref{sec:positive}. Covariance volume
here always means $|\det K_z|$. For $\|s\|<1$ the volume of the first qubit's steering
ellipsoid is $(4\pi/3)|\det K_z|/(1-\|s\|^2)^2$ \cite{milne}.
It is constant for the entangled pure states used in our comparison.
Our question concerns what a comparison of two values implies
before any qubit representation has been assumed.

\paragraph{A family of two-by-two tests.}
For every independent pair $a,b\in F^*$ and every $c\in F^*\setminus
\R u$, require the existence of $z\in\mathcal O$ with
\begin{equation}\label{eq:probe35}
 L_{a,b,c}(z)=
 \det\begin{pmatrix}
 (a\otimes u)z & (b\otimes u)z\\
 (a\otimes c)z & (b\otimes c)z
 \end{pmatrix}\ne0 .
\end{equation}
The witness may depend on all three scores. This tests whether
the two induced functionals on $\lin\{a,b\}$ can be made
independent. With $a=u$ it gives covariance. For general $a,b$
one has
\begin{equation}\label{eq:identity}
 L_{a,b,c}(z)=C_z\big(a(z_1)b-b(z_1)a,c\big).
\end{equation}
On the full vector space $F\otimes F$ this is a homogeneous
quadratic form of rank four and signature $(2,2)$, since its four
linear entries are independent. This rank is unrelated to $n$.

\subsection{Main results}
Call the following conclusion $\mathsf Q_2$. The cones on all types
admit simultaneous real order isomorphisms $S_X$ onto the complex
positive semidefinite matrix cones, taking $u_X$ to trace, with
\[
 S_{XY}(x\otimes y)=U_{XY}\big(S_X(x)\otimes S_Y(y)\big)U_{XY}^*
\]
for fixed unitary identifications $U_{XY}$ of the corresponding Hilbert spaces. In these coordinates
$\mathcal Q(X,Y)$ is the full cone of completely positive maps
for every $X,Y$, and $R_{A^2}$ consists of all unitary conjugations.
There is no trace bound on the rescaled cone.

\begin{theorem}[Two covariance volumes in dimension four]\label{thm:four}
Assume $\LT$, let $A$ be a generator with $n=4$, and suppose
\eqref{eq:cover} holds. The following are equivalent.
\begin{enumerate}
 \item $\mathsf Q_2$ holds.
 \item The orbit satisfies \eqref{eq:covtest}.
 \item The orbit satisfies \eqref{eq:probe35}.
\end{enumerate}
In each case $A$ has the quantum state space of a qubit and every
state on every type has a pure extension on two copies of its type.
\end{theorem}

\begin{theorem}[Sharp dimension bound]\label{thm:bound}
Assume $\LT$, let $A$ be a nontrivial generator, and suppose
\eqref{eq:cover} holds. For $n\le6$, condition \eqref{eq:probe35}
forces $n=4$ and $\mathsf Q_2$. For $n=7$ the condition is attained
on a finite orbit in a theory whose local cone is not a full complex
matrix cone. In that dimension any
orbit satisfying \eqref{eq:cover} and \eqref{eq:probe35} is finite.
\end{theorem}
\noindent
The boundary is for the full family \eqref{eq:probe35} under
\eqref{eq:cover}. In particular, it does not bound the dimension
of a general nonquantum system. Proposition~\ref{prop:finite48}
shows that in dimension four even a spanning set of pure states
of arbitrarily large finite cardinality, with all its products
in the orbit, does not suffice for the implication from
\eqref{eq:covtest}.

\section{Deducing quantum reconstruction}\label{sec:positive}

We give the deduction first to isolate the finite-orbit problem.
Sections~\ref{sec:reduction} and \ref{sec:small} establish the
exclusion it requires. Section~\ref{sec:seven} constructs the
example at the boundary.

\begin{proof}[Proof of Theorems~\ref{thm:four} and \ref{thm:bound}]
By Proposition~\ref{prop:exclude}, \eqref{eq:covtest} in dimension
four or \eqref{eq:probe35} through dimension six rules out a finite
orbit. In either case the orbit contains a nonproduct. Indeed an
invertible covariance is nonzero, and taking $a=u$ in
\eqref{eq:probe35} gives nonzero covariance for each pair of
nonconstant scores.

Under \eqref{eq:probe35}, even without a dimension bound, an
infinite orbit therefore meets all the hypotheses of \cite[Theorem~1]{orbit}.
That theorem gives $n=d^2$ for an integer $d\ge2$. This leaves only
$n=4$ through dimension six, and rules out an infinite orbit when
$n=7$. In dimension four a single nonproduct in the infinite orbit
containing all pure products suffices for $\mathsf Q_2$ by
\cite[Theorem~2]{orbit}. In the resulting matrix geometry every
density matrix $\sum_i\lambda_i |i\rangle\langle i|$ has a pure
extension with vector $\sum_i\sqrt{\lambda_i}\,|ii\rangle$ on two
copies. Theorem~\ref{thm:detseven38} proves existence at seven.

For the converse in dimension four, the unitary action on the pair
puts every pure two-qubit state in $\mathcal O$. For $0\le t<1$
take
\[
  |\psi_t\rangle=\sqrt{(1+t)/2}\,|01\rangle+
                  \sqrt{(1-t)/2}\,|10\rangle .
\]
The two Pauli means are $t e_3$ and $-t e_3$. The joint Pauli
matrix is diagonal with entries $\sqrt{1-t^2},\sqrt{1-t^2},-1$.
Subtracting the product of the means gives
\[
   K_t=\operatorname{diag}\bigl(\sqrt{1-t^2},\sqrt{1-t^2},-(1-t^2)\bigr).
\]
The absolute determinant is $(1-t^2)^2$. Since the two Schmidt
coefficients have product $\sqrt{1-t^2}/2$, this is the fourth power
of the pure-state concurrence. The choices $t=1/2$ and $t=0$ give
absolute determinants $9/16$ and $1$.

Given independent $a,b$, choose a full-rank qubit state $r$ with
$a(r),b(r)$ not both zero. Such states span the Hermitian matrices.
The row $f=a(r)b-b(r)a$ is nonzero and vanishes at $r$, hence is
nonconstant. A local change of basis on the first side of a suitable
$\psi_t$ gives a purification of $r$ with invertible covariance.
Thus $C_z(f,\cdot)$ is nonzero. Unitary rotations of a nonconstant
$c$ on the second side span the three-dimensional quotient by the
unit, since its traceless component sweeps a sphere of positive
radius. Apply the corresponding rotation to the second system of
the state. Its first marginal stays fixed and \eqref{eq:identity}
is nonzero for some rotation. This proves \eqref{eq:probe35}.
\end{proof}

\subsection{Finite certificates for the two tests}

The universal quantifiers in \eqref{eq:probe35} allow a finite
list of witness states. Let $z[c]=(I\otimes c)z$. Associate to $z$
the linear map
\[
     F^*/\R u\longrightarrow\bigwedge\nolimits^2 F,\qquad
           [c]\longmapsto z_1\wedge z[c].
\]
Evaluation against $a\wedge b$ gives exactly $L_{a,b,c}(z)$.
Choose orbit states whose maps form a basis of the span of all
these maps. There are at most $(n-1)\binom n2$ such states. If
any scores fail on this list they fail on the whole orbit. This
bound concerns preparations, leaving the score quantifiers intact.
The same span is obtained using actual reversible images of the
initial product, by continuity, density and closedness of a linear
subspace in finite dimension. Likewise, the strict inequalities
in \eqref{eq:covtest} persist under sufficiently close approximation
of each of its two witnesses. Product coverage in \eqref{eq:cover}
still refers to the closure.

For \eqref{eq:covtest} there is also a direct error check. Suppose
a measured matrix $\widetilde K$ has singular values $s_i$ and
$\|\widetilde K-K_z\|_{\mathrm{op}}\le\delta$ in the chosen bases.
The singular value perturbation bound gives
\[
       \prod_{i=1}^3\max\{s_i-\delta,0\}
        \ \le\ |\det K_z|\ \le\ \prod_{i=1}^3(s_i+\delta).
\]
Two disjoint intervals with positive lower ends certify the strict
test. This estimate presupposes the orbit and coverage hypotheses.
It estimates neither the distance to a quantum theory nor the error
in those hypotheses.

\subsection{What is attainable in a single instrument?}

\begin{corollary}[Exact heralding]\label{cor:herald}
Under either determinant criterion of Theorem~\ref{thm:four}, or the
positive criterion of Theorem~\ref{thm:bound} with $n\le6$, let
$(M_i)$ be a finite quantum instrument between any two types.
For every $0<p<1$ one physical instrument has branches $pM_i$
and a failure outcome.
\end{corollary}

\begin{proof}
All two-qubit unitaries are available in the reversible closure.
Their placements on $A^j$, $j\ge2$, generate all unitary conjugations
in the closure. In iterated product coordinates each placement acts
on the indicated tensor factors, as is seen on the spanning product
inputs. The Lie algebra contains $\mathrm i$ times each
nonidentity Pauli string of weight at most two. To obtain a prescribed
longer string, remove one occupied site and change the Pauli factor
at another occupied site. Commute this shorter generator with a
two-site generator carrying the missing factor and, at the shared
site, the third Pauli matrix. This gives a nonzero multiple of the
desired generator. These strings span the special unitary Lie algebra.
In compatible coordinates the individual reversible channels are
unitary conjugations, since they and their inverses are completely
positive and trace preserving. Hence actual unitary conjugations
are dense on registers into which every type embeds as a factor.

This is the setting of the program correction argument of
\cite[Proposition~A.1]{clock}. We give the construction to track the
common probability. Write $X$ for the input with Hilbert dimension
$d$. Dilate the instrument to an isometry $V$ by appending an
orthonormal flag for each Kraus label. The flags can be read exactly
using copies of a binary test with two perfectly distinguished
inputs. Its affirmative effect $E$ on a type of Hilbert dimension $b$
has eigenvalues zero and one, so $1\le h=\rank E<b$. Products
of orthonormal eigenvectors at zero and one provide as many
readable labels as needed. Use $\ell$ copies
as a separate register $B$ with $b^\ell>d^2h^\ell$. Include padding
in the flagged output $Y$ so that $XYB$ is reversibly identified with
a register of at least two qubits. Append a pure blank to $V$ on
this padding.

Use output order $Y,X,B$ and put $H=I_X\otimes E^{\otimes\ell}$,
$S=\HH_Y\otimes\supp H$, $W=V\otimes f$ for a unit eigenvector $f$
of $H$ at one. For $p<q<1$ prescribe the projection to $S$ of a
unitary with input program $YB$. Its blocks in a program basis are
\[
 A_0=\sqrt q\,W,\qquad
 A_{ji}=d^{-1/2}(I_S-qWW^*)^{1/2}|j\rangle\langle i|,
 \quad 1\le j\le\dim S,\quad 1\le i\le d,
\]
with surplus blocks zero. The program dimension is at least
$1+d\dim S$ by the choice of $\ell$. The blocks satisfy
$\sum_a A_a A_a^*=I_S$, so these rows extend to a unitary. The
correction blocks $A_{ji}$ form a basis of maps from $\HH_X$ to
$S$ because $q<1$.

Choose an actual unitary arbitrarily close to this completion up
to global phase. The perturbed correction blocks still form a basis.
Express the difference between $A_0$ and the perturbed blank block
in that basis with coefficient vector $v$. By continuity $\|v\|$
can be arbitrarily small. Prepare the program proportional to
$|0\rangle+v$. Its projected amplitude is exactly
$\sqrt{q/(1+\|v\|^2)}\,W$. Testing $H$ and discarding $XB$ therefore
gives the flagged isometry with probability $q/(1+\|v\|^2)>p$
for a sufficiently close approximation. To see this even for a
nonprojective effect, write $R$ for the isometry after inserting
the program, $\Pi$ for the projection onto $S$ and
$\lambda=q/(1+\|v\|^2)$. Since $\Pi R=\sqrt\lambda W$, partial
trace cyclicity on $XB$ gives
\[
 \Tr_{XB}[(I_Y\otimes H)R\rho R^*]
 =\Tr_{XB}[(I_Y\otimes H)\Pi R\rho R^*\Pi]
 =\lambda V\rho V^*.
\]
Here $H$ fixes $f$ and vanishes off its support. Thin the
successes by an independent coin to probability $p$, read the
flags, combine equal outcome labels and discard the padding.
\end{proof}

The probability is independent of the input. The argument uses
the ability to prepare every program state and does not assert
that probability one is attainable. The countable circuit model
in \cite[Sec.~5]{orbit} has full unitary closures on registers but
only countably many exact one-qubit unitary channels.

\section{What a finite orbit forces on local scores}\label{sec:reduction}

Write $G_j=R_{A^j}$ and $\Delta_j=\Omega_{A^j}$. We call an element
of $G_j$ a gate and let it act on rows by pullback. Padding means
tensoring with copies of $u$. A row on several slots \emph{splits}
if it is a simple tensor of single-slot rows. We use the finite-action
argument of \cite[Appendices~A--F]{orbit}. The point requiring care
is that a single interior first marginal can replace a test on all
pairs of scores in this argument. An invertible $K_z$ supplies
such a marginal. Otherwise a nonconstant supporting score at $z_1$
takes its extremal value on every first conditional state obtained
by a test on the other side. Its covariance with every score then
vanishes by spanning, contrary to invertibility.

\begin{lemma}[Rows and transport for a finite orbit]\label{lem:orbit38}
Assume $\LT$, $n>1$, and a finite orbit $\mathcal O$ of $G_2$
containing all pure products. Assume at least one of the following.
\begin{enumerate}
\item For every nonconstant real $f$ there are $z\in\mathcal O$
and a real $h$ with $C_z(f,h)\ne0$.
\item Some $z\in\mathcal O$ has an interior first marginal.
\end{enumerate}
Then every $G_j$ is finite. There is an inner product on $F$ whose
tensor powers make all gates orthogonal. In orthonormal coordinates
$u=m^{\mathsf T}$ with $m$ the first marginal of the orbit mean.
There are a finite field $k$ of characteristic $p$, a nonzero
$k$-vector space $D$ with $|D|\le n$, and orthonormal complex rows
$b_x$ for $x\in D$, with $b_0=u$, having the following properties.
\begin{enumerate}
\item On $j$ slots put $b_x=\bigotimes_i b_{x_i}$ for $x\in D^j$.
Each gate permutes these rows up to phases, acting linearly over $k$
on their labels. For each $x\ne0$ in $D$ some two-slot gate sends
$(x,0)$ to a pair of nonzero labels. We call this \emph{activation}.
For every $x\in D^j$,
\[
       P_x(r)=|b_x(r)|\le \pi_x:=\max_{\Delta_j}|b_x|\le1
                      \qquad (r\in\Delta_j).
\]
\item A \emph{weight} on tuples of labels is a circle-valued function
at each length, equal to one at zero, invariant under simultaneous
gates and multiplicative under concatenation. Each unary weight $U$
satisfies $U^{2p}=1$, and $U(x+y)/(U(x)U(y))$ is a pair bicharacter,
that is, a binary weight which is a character in each argument.
Two ordered lists of $k$-linearly independent labels can be carried
one to the other by a gate after zero padding exactly when all unary
weights match on corresponding entries and all pair bicharacters
match on corresponding pairs.
\item Either all pair bicharacters are trivial or there is a
nondegenerate symmetric, alternating or Hermitian form $\beta$ over
$k$ such that matching the pair data is equivalent to matching
\[
               \beta(x,y)=\sum_i\beta(x_i,y_i).
\]
Write $x\perp y$ when all pair bicharacters are trivial on $(x,y)$
and $(y,x)$. In the form case this means $\beta(x,y)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Finiteness and the mean.}
The pure local points form a finite set by fixing one pure product
factor. Hence $\Delta_1$ is a polytope. All members of $\mathcal O$
are pure, so the state in the second hypothesis cannot be a product.
For a Lie algebra element $L$ of $G_j$, supply a product state $v$
on the other slots and test there with a product outcome $h$
with $h(v)>0$. The resulting map on the remaining slot for the
gate $\exp(tL)$, divided by $h(v)$, is
\[
       I+tB+O(t^2),\qquad
       B=(I\otimes h)L(I\otimes v)/h(v).
\]
It preserves the cone for both signs of $t$. Taking powers at
$t/N$ gives a group of cone automorphisms $\exp(tB)$, fixing each
extreme ray by continuity. Thus $B$ is diagonal in a fixed basis of
independent extreme rays. Strictly positive spanning tests can be
obtained by mixing local outcomes with $u$. Spanning over $h,v$
now makes every one-slot matrix slice diagonal. In the product
basis any off-diagonal entry differs in some slot and hence
vanishes. Finally $u^{\otimes j}L=0$ forces the diagonal to
vanish too. The compact matrix group $G_j$ has zero Lie algebra
and is finite.

Apply \cite[Lemma~10]{orbit} to the groups $G_j$ and bases $\Delta_j$.
Its hypotheses are compactness, invariance, permutations and placement,
product preparations and bounded probabilities for a spanning family of
product tests. Scale the common metric to give $u$ dual norm one
and write $u=m^{\mathsf T}$. The vectors $m^{\otimes j}$ are
invariant. Averaging over $G_2$ has rank one, since the orbit
spans and the average is the same on every orbit member. Hence
$m\otimes m$ is the orbit mean. This mean is interior by spanning
and positive averaging weights, and $m$ is interior by marginalization.

\emph{The two uses of covariance in the product-direction argument.}
We show that some nonconstant complex row has all its padded
pullbacks split at every length. We use the proof of
\cite[Theorem~12]{orbit} on its finite action, taking the initial
projection there to be the identity. We detail the hypotheses
since that paper obtains its finite action by projection from
an infinite orbit. The contradiction from lifting the finite
action to that orbit plays no role here.

Both local hypotheses give the same useful fact. For any real
linear map $B$ nonconstant on $\Delta_1$,
\begin{equation}\label{eq:image}
  Bz_1\notin\ext(B\Delta_1)\quad\text{for some }z\in\mathcal O .
\end{equation}
Indeed, under the first hypothesis take a nonconstant component of
$B$ and a covariance witness for it. An extreme image would fix
the entire $B$-value on every conditional state of positive mass
for every opposite binary test. Spanning would make the indicated
covariance zero. Under the second hypothesis take a short segment
through the interior marginal in a direction detected by $B$.

First, each nonconstant real row $f$ has a translate of $f\otimes u$
outside the additive space $F^*\otimes u+u\otimes F^*$.
Otherwise a basis of the span of those translates, starting
with $f\otimes u$, gives an equivariant coordinate map
$z\mapsto Bz_1+Cz_2$ with $B$ nonconstant. Its image is
$B\Delta_1+C\Delta_1$, the convex hull of images of pure products.
Some pure product has extreme image and hence the entire orbit
has extreme images by equivariance. In particular $Bz_1$ is
extreme in $B\Delta_1$ throughout the orbit, contradicting
\eqref{eq:image}. The same nonadditivity follows for complex rows by taking
a nonconstant real or imaginary part. This proves the activation
input of \cite[Lemma~11]{orbit}.

Second, group two slots into a letter with mean $M=m\otimes m$.
The common fixed space at length $l$ is spanned by
$M^{\otimes l}$. Indeed this already holds for independent
copies of $G_2$ by the rank-one averaging calculation. Suppose no nonconstant grouped row has
all padded translates split across letters. The orbit growth
estimate of \cite[Lemma~13]{orbit} then applies. To see the additive
exclusion it requires, suppose a real centered row of norm one has
only additive translates at every length. Minimize its width
(maximum minus minimum) over all such rows. The minimum $b$ is
positive by compactness and spanning. In any translate each centered
one-letter summand $f_i$ inherits the property, by acting on its
position with fresh letters and contracting the others at $M$.
Widths add since products attain simultaneous extrema, while
squared norms add by orthogonality. Thus $b\ge b\sum_i\|f_i\|$ and
$\sum_i\|f_i\|^2=1$. Only one summand survives in each translate.
This would be a grouped product direction. A complex additive row
would give a real one by taking components.

For the opposite estimate take a real subspace $E\subset F\otimes F$ containing $M$,
minimal of dimension greater than one subject to invariance of
$E^{\otimes l}$ under $G_{2l}$ for all $l$.
The contraction argument of \cite[Theorem~14]{orbit} applies
on the full bases. It uses the product metric, the interior
invariant mean, the assumed absence of a grouped product
direction and contractions by preparations and tests. In
particular, for a preparation $z$ and a test row $h$ on a letter
and an auxiliary register $B$, the contraction
$\operatorname{Tr}_B(zh)$ of their outer product is a physical
map. Prepare $z$, test the input jointly with its $B$ portion,
and retain the other output. Closing the cone of these maps
preserves positivity with spectators. The cited projection theorem
places $Q_E$, the orthogonal projection onto $E$, in this cone.
This additional membership permits a partial trace over any
discarded letters of a restricted group element. Insert a copy of
$Q_E$ on each traced wire in a lift, expand it in the contractions
above, project also the retained inputs and outputs and take a
limit. Each term before the outer projections is a rescaled
circuit with a preparation and an outcome. In particular, writing
\[
 H_l=G_{2l}|_{E^{\otimes l}},\qquad
 \Delta_l^E=Q_E^{\otimes l}\Delta_{2l},
\]
for $h\in H_l$ its partial trace over $l-a$ letters maps the
cone over $\Delta_a^E$ into itself. With no retained letters
this gives $\Tr h\ge0$. The average trace equals one by the
fixed-space calculation.

The original-slot exchanges give $Q_E=Q_0\otimes Q_0$.
Indeed commuting $Q_E\otimes Q_E$ with exchange of positions
one and three makes every two-by-two minor of the tensor
coefficient matrix of $Q_E$ vanish. Internal exchange and
$Q_EM=M$ give identical factors fixing $m$. Restriction to
$F\otimes m$ makes $Q_0$ an orthogonal projection. It is a
normalization-preserving map in the closed event cone by supplying $m$ and
discarding the second output of $Q_E$. Set $\Lambda=Q_0\Delta_1$.
This is a spanning polytope on $Q_0F$ of positive affine
dimension. The orbit $Q_E\mathcal O$ contains all products of
vertices of $\Lambda$ by pure lifts. They are extreme in the
projected base, since an extreme image marginal factors after
projection by conditioning a lift on opposite tests. Equivariance
therefore makes every member extreme.

The required strict count is $|Q_E\mathcal O|>\dim E$.
A vertex basis of $\Lambda$ supplies $\dim E$ independent
products. By \eqref{eq:image} with $B=Q_0$ another member has a
nonextreme first marginal. This gives the strict count needed
after \cite[Theorem~14]{orbit}.

For clarity, the projected bases admit products and marginals
because $Q_0$ fixes normalization. For any cut, an extreme
projected marginal forces factorization in the projected base.
Indeed apply a spanning family of tests to the opposite part of
a lift, project the conditionals, and use extremality. This first
factors the state after projecting just the retained part, and
then one projects the opposite part. Consequently all products
of $l$ members of $Q_E\mathcal O$ belong to one spanning orbit
of extreme points under $H_l$, by independent placements.
Also every row $f$ on $E$ extends to $fQ_E$ on the grouped letter.
For $g\in G_{2l}$ restricting to $h$, write $u'=u\otimes u$
and $u_E=u'|_E$. Then
\[
 ((fQ_E)\otimes(u')^{\otimes(l-1)})g
 =\big((f\otimes u_E^{\otimes(l-1)})h\big)Q_E^{\otimes l}.
\]
The extension is injective, so orbit sizes agree exactly.
It preserves product and additive forms, hence their exclusions
on the full space apply to the restricted action as well.

These checks supply the finite-action inputs of
\cite[Appendices~B--E, results~15--23]{orbit}. In particular the
local image $\Lambda$ is polyhedral, the projected orbit has
a linear dependence, and the partial traces preserve the required
cones. No transitivity on all vertices of higher
powers enters these results. Writing $r=\dim E$, Theorem~23
there gives a fixed nonzero $x\in E$ orthogonal to $M$ whose
orbit after padding by $M$ to $l$ letters has size $O(r^l)$.
Metric duality and the commuting projections identify that
orbit with the orbit of the corresponding padded row on the
full grouped spaces. Lemma~13 there gives a lower bound
$\exp(c l\log l)$ for some $c>0$ and all large $l$, a contradiction.
Thus a grouped product direction exists. Exchanging one slot
of any grouped factor with a fresh unit slot forces that factor
itself to split, since its two-slot rank is now the rank across
a grouped cut. Any nonunit one-slot factor of the original row
has the desired property, by leaving its partner idle.

\emph{From a product direction to labels.}
We recall the orthogonalization in \cite[Appendix~F]{orbit}.
Call a line admissible if all its padded translates split.
This is a closed condition by the flattening minors, inherited
by subproducts by leaving unused slots idle. The unit line is
isolated among admissible one-slot lines. Otherwise a limiting
secant, normalized at $m$, gives a nonconstant row with only
additive two-slot translates by differentiation of the minors
at $u\otimes u$. For unit-norm representatives of the other
lines the absolute value at $m$ is uniformly below one by
compactness. Nonadditivity permits splitting one nonunit factor
into two nonunit factors repeatedly. Evaluation at the invariant
mean then shows that every nonunit admissible row vanishes at $m$.

By compactness some nonunit line has arbitrarily many factors
in each neighborhood within single translates. Otherwise a
finite cover bounds the number of nonunit factors. Taking
subproducts and limits, every power of this line is admissible.
Generate one-slot lines by taking factors of translates of
such powers padded with units. Parallel placement shows that
products of these lines are mapped to products of these lines.
On their span every conjugate of a placed unit-line projection
fixes or kills each generating product, so these projections
commute. Their one-slot operator slices generate a commutative
adjoint-closed algebra, by placing two parent projections with
only the selected slot shared and contracting the other slots.
Each gate normalizes its tensor power, since conjugating a placed
slice amounts to conjugating the parent on the enlarged register
and contracting the auxiliary positions. The minimal blocks of
this algebra are therefore permuted on powers. The unit is a
one-dimensional block. A smallest nonunit block of dimension
$s$ padded with the unit is sent to two nonunit blocks by
activating any nonzero member. Hence $s\ge s^2$, so $s=1$.
The rank-one blocks are closed under products and pullbacks
in this sense. Keep a minimal nontrivial sublist containing
the unit whose powers are preserved. This gives the orthonormal
rows $b_x$ and activation, with phases by isometry.

For a joint state $z$ on two registers, if $P_x(z_1)=\pi_x$, then
\begin{equation}\label{eq:peak34}
           (b_x\otimes h)z=b_x(z_1)h(z_2)
                       \qquad\text{for every opposite row }h .
\end{equation}
Indeed equality in the complex disk of radius $\pi_x$ fixes the
row value on all normalized conditionals, and binary tests span.
These peaks are positive by spanning and unchanged by unit padding
by discarding and independent preparation. These are precisely
the conditioning inputs to \cite[Lemmas~24--28]{orbit}.
Together with minimality, activation, placement and permutations
they give an elementary abelian additive alphabet, the field $k$
of its additive endomorphisms commuting coordinatewise with every
label action on every power, and the weight and transport statements
in part~2. The bound on peaks is derived only now. For $x\ne0$
the single-entry frame $x$ can be transported to the concatenation
of $1+2p$ copies of $x$, since unary weights have order dividing
$2p$ and pair characters have order dividing $p$. Evaluating on
products of maximizers gives $\pi_x\ge\pi_x^{1+2p}$.

\emph{The invariant form.}
Identify the $p$th roots of unity with the additive group of
$\mathbb F_p$. The pair bicharacters are then invariant bilinear
forms over $\mathbb F_p$, summed across slots. If there is a
nonzero one $B$, its left radical is zero by minimality, since
the radicals on powers are Cartesian powers preserved by the gates.
Thus $B$ is nondegenerate. Every other invariant form is
$B(\lambda x,y)$ for a unique $\lambda\in k$, by solving for the
endomorphism in the first variable and using invariance on all
powers. Define $\beta$ by the nondegenerate field trace pairing
\[
      \operatorname{tr}_{k/\mathbb F_p}(\lambda\beta(x,y))
          = B(\lambda x,y)\qquad(\lambda\in k).
\]
The form is linear in the first variable and captures all pair
data. Write $B(x,\lambda y)=B(\bar\lambda x,y)$ and
$B(y,x)=B(c x,y)$ using the same endomorphism argument.
The adjoint on the field is an automorphism. Transposing twice
gives $c\bar c=1$, and computing $B(y,\lambda x)$ in the two
orders gives $\bar{\bar\lambda}=\lambda$. Hence $\beta$ is
conjugate-linear in its second variable and
$\beta(y,x)=\bar c\,\overline{\beta(x,y)}$. With trivial involution
the form is symmetric or alternating. Otherwise multiplying
$\beta$ by a scalar $s$ with $s/\bar s=c$ gives a Hermitian form.
Such an $s$ exists because the image of $s\mapsto s/\bar s$ is
the norm-one group by cyclicity of $k^\times$.
\end{proof}

\section{The finite alternatives through dimension six}\label{sec:small}

Throughout the next two subsections assume the hypotheses of
Lemma~\ref{lem:orbit38}. Two features of the dimension bound will
matter. The additive group of the alphabet needs at most two
generators when $n\le6$, since its order is then a prime power
at most six. Also, if there are three nonunit row lines, their span
and its complex conjugate cannot be orthogonal in the centered space.

\subsection{Peaks and phases}

Use the notation $b_v g=\omega_g(v)b_{Gv}$ for a gate and its label
action, with phases of modulus one. Call two
words disjoint when their nonzero positions are disjoint. In all
transport arguments one can append zero labels and prepare
independent states on the extra slots. This preserves peaks by
marginalization and independent preparation.

\begin{lemma}[Overlapping rows]\label{lem:smallphases}
If $v\perp w$ and $P_v(r)=\pi_v$, then
\begin{equation}\label{eq:orthpeak36}
                 P_{v+w}(r)=\pi_v P_w(r).
\end{equation}
For orthogonal pairs there is a symmetric phase $d(v,w)$, unchanged
by column permutations and by adjoining or deleting columns with
at least one zero entry. It equals one on disjoint pairs and satisfies
\begin{equation}\label{eq:smallphase}
  d(Gv,Gw)=d(v,w)\frac{\omega_g(v+w)}
                            {\omega_g(v)\omega_g(w)} .
\end{equation}
\end{lemma}

\begin{proof}
For \eqref{eq:orthpeak36} suppose $v\ne0$. Append a private slot
to $w$ with a nonzero label $a$. The independent pair
$(v,0),(w,a)$ has the same unary and pair data as separate copies
of these two words on disjoint slots. Transport the disjoint pair to
it. Evaluate the pullbacks on $r$ with an independent maximizer
for $a$. In the output the first disjoint row attains its peak, so
\eqref{eq:peak34} factors its product with the second. Taking moduli
and cancelling $\pi_a>0$ proves the claim. The case $v=0$ is immediate.

Write $R_g(v,w)=\omega_g(v+w)/(\omega_g(v)\omega_g(w))$.
Successive pullbacks first by $g$ and then by $h$ give
$R_{gh}(v,w)=R_g(v,w)R_h(Gv,Gw)$ by additivity of the labels.
For disjoint words $v,w$ with disjoint images $Gv,Gw$, the phase
ratio on the right of \eqref{eq:smallphase} equals one. Indeed,
evaluate at a product of maximizers of the two image rows, use
peak preservation and \eqref{eq:peak34}, and cancel the nonzero
product of the two values. Consequently, for a pair obtained by
transport from disjoint words, the phase ratio of that transport
depends only on the resulting pair. Compose one such transport
with the inverse of another to see this, with zero padding whenever
necessary. Denote the value by $d$. It is symmetric, equals one on
disjoint pairs and multiplies under parallel concatenation.

An arbitrary orthogonal pair acquires a disjoint source after
adjoining two columns $(a,0),(0,a)$ with $a\ne0$. The extended
pair is independent, and its disjoint copies have matching data.
Define $d$ by this extension. Adjoining both of two possible
extensions and using multiplication gives independence of the
choice, agreement with the previous definition, and invariance
under adding any disjoint columns. Slot permutations carry no
phase. Composing transports, leaving the private columns idle,
gives \eqref{eq:smallphase}.
\end{proof}

Call a label saturated at $r$ when $P_v(r)=1$. The saturated
labels form an additive subgroup. Indeed, for two nonzero
saturated labels $v,w$ use disjoint copies of them and add
$2p$ common copies of the block $(v,w)$, where $p$ is the
characteristic of $k$. In other words transport the two disjoint
rows to $(v,0,v,\ldots,v)$ and $(0,w,w,\ldots,w)$. The private copies ensure independence,
and the common copies preserve all data by the exponent bounds
in Lemma~\ref{lem:orbit38}. On independent copies of $r$ both
pullbacks have modulus one. Their product therefore has modulus
one by \eqref{eq:peak34}, giving $P_{v+w}(r)^{2p}=1$. This
proves closure under addition and hence under subtraction.

If $x\perp x$, then $\pi_x=1$. Indeed, at a maximizer,
\eqref{eq:orthpeak36} gives $P_{(j+1)x}=\pi_xP_{jx}$. Iteration
around the prime line gives $\pi_x^p=1$.

\subsection{A second-moment argument in characteristic two}

The number of saturated local labels is constant on local pure
states. The number on a pure product is the product of the two
counts because all moduli are at most one. This product count is
constant on $\mathcal O$ by the monomial action. Fixing the second
pure input gives the assertion, since the zero label always counts.

\begin{lemma}[A self-orthogonal binary label]\label{lem:smallsharp}
In characteristic two, if $x\perp x$ then every local pure state $r$
satisfies $P_x(r)\in\{0,1\}$.
\end{lemma}

\begin{proof}
Suppose $x\ne0$ and $t=P_x(r)>0$. Fix $N\ge5$ with
$N\equiv1\bmod 4$. Write $E(a)=(a,\ldots,a)$ on $N$ slots, and
let $w_i$ be $E(x)$ with entry $i$ replaced by zero. Each $w_i$
has trivial unary weights since $4$ divides $N-1$. It is orthogonal
to every $E(a)$, since $N-1$ is even, and to every $w_j$ by
$x\perp x$.

For a slot $j$ write $e_j a$ for a word supported there with
entry $a$. For a $k$-basis $(a_b)$ of $D$, choose a retained
output slot $1$ and $Nh$ private targets $(i,q)$ outside the
original $N$ slots. Require the following simultaneous pullbacks
of labels, for all $b$ and $1\le i\le N$, $1\le q\le h$,
\[
 e_1 a_b\ \longmapsto\ E(a_b),\qquad
 e_{(i,q)}x\ \longmapsto\ e_{(i,q)}x+w_i .
\]
Each list is independent, as seen first on the private slots and
then on the original slots. Linearity fixes the retained pullback
for every label. Extra zero padding is supplied with independent
inputs and unused outputs are discarded. A single gate realizes
the prescription by Lemma~\ref{lem:orbit38}. Diagonal repetition preserves the data since $N\equiv1\bmod4$,
and adding the $w_i$ preserves them by the preceding orthogonality
and the disjointness of the private slots.

Prepare $r^{\otimes N}$ and a separate maximizer $s$ of $P_x$ on
each target. Measure the same bounded complex score representing
$b_x$ on every output target, with the score fixed for all $N,h$. Such a score is obtained by randomizing
a spanning list of binary tests and rescaling the reported values.
Divide each score by its individual pullback phase and $b_x(s)$,
both of modulus one. Let $Y_i$ be the average of these adjusted
scores in group $i$. Let $L$ be the value of $b_x$ on the
conditional retained state given all the target readings, divided by
the retained pullback phase for $x$. Thus $|L|\le1$. Every label
saturated at $r$ remains saturated on the conditional state almost
surely. Only membership in the saturated set is asserted here.
Its unconditional output modulus is one by diagonal
repetition, so equality holds in the disk bound for all positive
conditionals.

For fixed $N$, pass to a subsequential limit in law as $h\to\infty$
of these bounded variables, keeping the notation. In the limit
$|Y_i|\le1$ almost surely.
Indeed each adjusted score has conditional mean of modulus at most
one given previous readings. Subtracting these conditional means
produces orthogonal martingale differences. Their group average
has mean square $O(1/h)$ by the uniform bound on the score.
The averages of conditional means lie in the closed unit disk,
so every limiting law is supported there. Uniform boundedness
also permits passage to the limit in all second moments.

For the limiting variables, the phase rule and product evaluation give
\[
 \begin{aligned}
 \mathbb E Y_i^2 &= d(w_i,w_i),\\
 \mathbb E Y_iY_j &= d(w_i,w_j)b_x(r)^2 &&(i\ne j),\\
 \mathbb E L Y_i &= d(E(x),w_i)b_x(r).
 \end{aligned}
\]
In the first line repeated targets contribute only $O(1/h)$ before
the limit. For distinct targets the pullbacks overlap only on the
original slots, so the private columns drop out of $d$. The sums of
their labels there are respectively $0$ and a word with exactly
two entries $x$. In the last line, summing the unnormalized
conditional states computes the product of the retained and target
rows. The sum $E(x)+w_i$ has just one entry $x$.

Since $|\mathbb E Y_i^2|=1$, each $Y_i^2$ is a fixed phase almost
surely. In particular $|Y_j|=1$ and
$\overline{Y_j}=\overline{d(w_j,w_j)}Y_j$ almost surely.
Hence $|\mathbb E Y_i\overline{Y_j}|=t^2$ for $i\ne j$.
Choose phases $c_i$ so that $\mathbb E Lc_iY_i=t$. Cauchy--Schwarz
now gives
\[
 N^2t^2 \le \mathbb E|L|^2\,\mathbb E\left|\sum_i c_iY_i\right|^2
          \le \mathbb E|L|^2\bigl(N+N(N-1)t^2\bigr).
\]
The largest value of $P_x^2$ on the compact set of states
retaining the original saturations bounds $|L|^2$ from above,
both before and after the limit. This maximum is therefore at
least $Nt^2/(1+(N-1)t^2)$ for every allowed $N$. Letting $N$
increase shows that one state saturates $x$ and all the old labels.
Every pure state with positive weight in a decomposition does so as well. Constancy of the count proves
that $r$ already saturates $x$.
\end{proof}

\subsection{The remaining label actions}

\begin{proposition}[Exclusion of small finite orbits]\label{prop:exclude}
Assume $\LT$, let $n=\dim_{\mathbb R}V_A$ satisfy $2\le n\le6$,
and suppose one finite orbit $\mathcal O$ of $R_{A^2}$ contains
all pure products. The determinant test \eqref{eq:probe35} fails
on $\mathcal O$. In dimension four the two-covariance test
\eqref{eq:covtest} also fails.
\end{proposition}

\begin{proof}
Suppose one of the indicated tests holds. Either test allows
Lemma~\ref{lem:orbit38} to be applied. In the determinant test
taking one row to be the unit gives hypothesis~1 of that lemma.
An invertible covariance also gives that condition, since no nonzero
class modulo $u$ can lie in its left kernel.
The orthogonal row lines give $2\le |D|\le n$, so the prime power
$|D|$ is one of $2,3,4,5$.

No local state can saturate all labels. Otherwise a pure state
in its decomposition does so, and its tensor square saturates
all pair labels. Then every member of $\mathcal O$ has that
property. By \eqref{eq:peak34} a nonconstant real component
of a nonunit first row would have zero covariance against every
second row throughout the orbit.

\emph{All labels self-orthogonal.}
If $|D|$ is prime, a maximizer for any nonzero label saturates
the entire alphabet by additive closure. Thus $|D|=4$ in this
case. Any two distinct nonzero labels generate $D$ additively,
so they cannot both be saturated. Lemma~\ref{lem:smallsharp}
implies that the three nonunit rows have disjoint supports on
the local pure states, each nonempty by spanning. Select a
nonzero real or imaginary part of each. They are independent
real centered rows by these supports.

Every pair modulus on $\mathcal O$ is zero or one, by transport
from products. Take two of the selected real rows as the first
two scores in \eqref{eq:probe35}. If both vanish on the first
marginal, the determinant is zero. Otherwise one underlying
label is saturated there. All first conditionals given a binary
test on the second slot, and all pure components of positive
weight in them, retain this saturation. The other label vanishes
on all those components. Hence the other score has zero joint
expectation with every probe row by spanning. Again the
determinant is zero.

For $n=4$ the three selected real rows exhaust the centered
space. The other component of each complex row vanishes on
the supports of the other two and is therefore proportional
to the chosen component. Rephase to real rows. Every pure local
state saturates exactly one nonunit label by constancy of the
count and spanning. Hence a pair in $\mathcal O$ has exactly
four nonzero entries in these product coordinates, including
the unit, each of modulus one. For invertible covariance no
nonunit marginal entry can be saturated by \eqref{eq:peak34}.
All nonunit marginal entries must therefore vanish. The
covariance is the joint $3\times3$ block with just three
nonzero entries. Invertibility forces one per row and column,
so the absolute determinant is always one in these bases.
This rules out \eqref{eq:covtest}, since a common change of
bases multiplies all absolute determinants by the same factor.

\emph{A nonzero diagonal value.}
There is now a nondegenerate invariant form $\beta$ over $k$
with $\beta(x,x)\ne0$ for some $x$. For any additive character
$\chi$ of $k$ set
\[
                f_\chi(r)=\sum_{x\in D}\chi(\beta(x,x))P_x(r).
\]
The product $f_\chi(r)f_\chi(s)$ is constant on local pure
inputs $r,s$ because the corresponding weighted sum of pair moduli on
$\mathcal O$ is invariant. Indeed the label action preserves
the sum of the two form values. Hence $f_\chi$ is constant on
pure points, by fixing a nonvanishing factor if one exists.
Fourier inversion gives constancy of the sum of the moduli at
each fixed diagonal value.

For $D=\mathbb F_2^2$ over $\mathbb F_2$ the nonalternating
form is symmetric. Its diagonal is a nonzero linear functional.
Let $x$ be the unique nonzero isotropic element and $y,z$ the
other two. Then $P_x$ is constant on pure points and equals
one by the peak calculation. We have $y+z=x$ and
$\beta(y,z)=0$, since otherwise the matrix in the basis $y,z$
would have all entries one. At a pure maximizer of $P_y$,
\eqref{eq:orthpeak36} gives $1=P_x=\pi_yP_z$, contradicting
the exclusion of simultaneous saturation.

In the other cases $D$ is one-dimensional over $k$. Over
$\mathbb F_2$ and $\mathbb F_3$ the nonzero diagonal values
are all the same, as they are for a Hermitian form over
$\mathbb F_4$ with nontrivial involution. Over $\mathbb F_5$
they are, up to scale, $1$ and $-1$. In none of these cases
can the sum of two nonzero diagonal values equal a nonzero
diagonal value. This contradicts the activation of a padded
nonzero label into two nonzero positions.

\emph{The symmetric form over four elements.}
It remains to consider $D=k=\mathbb F_4$ with $\beta(x,y)=xy$
after rescaling. Write $t^2=t+1$ with $t\notin\{0,1\}$.
The two-slot label actions have matrices
\[
 M_a=\begin{pmatrix}a&1+a\\1+a&a\end{pmatrix},\qquad a\in k.
\]
Indeed the sum of the squares in each column is one. Thus each
column sums to one. Orthogonality of $(a,1+a)$ and $(b,1+b)$ gives
$1+a+b=0$. There is a mixing action $M_t$
or $M_{t^2}$ by activation, and exchange gives both.

The rows can be chosen real even for $n=5,6$. Put
$B_{xy}=|\langle b_x,\overline{b_y}\rangle|$ in the complexified
dual metric. The real isometry with label action $M_t$ applied
to the two padded rows gives
\[
                    B_{xy}=B_{tx,ty}B_{t^2x,t^2y}.
\]
Cycling this relation shows that every positive entry and both
its cyclic translates equal one. The three-dimensional centered
span of the nonunit rows and its conjugate in complex dimension
$n-1\le5$ cannot be orthogonal. Thus some nonunit entry is
positive. Its cyclic translates show that conjugation permutes
the three lines and commutes with multiplication by $t$.
An involution commuting with a three-cycle fixes all three
points. Choose real representatives and their tensor products, using the
phase rule in these new coordinates. All phases are now signs.

We need just one relation among the signs of each mixing gate.
Write $i=1$, $j=t$, $l=t^2$ and set
\[
 v=(i,0),\quad w=(j,l),\qquad v'=(j,0),\quad w'=(i,l).
\]
For either mixing gate $g$ we claim
\begin{equation}\label{eq:smallsigns}
             \omega_g(v)\omega_g(w)=\omega_g(v')\omega_g(w').
\end{equation}
Append one common column $(l,l)$ to each pair and leave it
idle. Both pairs are now orthogonal since $l^2=ij$. The two
$d$ values coincide. Deleting the disjoint column $(0,l)$
leaves $(i,j),(l,l)$ in one case and $(j,i),(l,l)$ in the
other. Symmetry gives equality. On the initial two slots,
$M_t$ sends the pairs to
\[
       ((j,l),(i,0)),\qquad ((l,i),(0,j)).
\]
Deleting the disjoint columns again gives equal $d$ values
by symmetry. The other mixing action only exchanges positions.
Since $v+w=v'+w'$, applying \eqref{eq:smallphase} to the two
extended pairs proves \eqref{eq:smallsigns}.

Fix a local pure point $r$. Every member of $\mathcal O$ is
$g(r\otimes r)$. For a mixing gate, write $R_a$ for the first
marginal coordinate and $T_{ab}$ for the joint coordinates in
these real rows. The displayed label images give
\[
 \begin{aligned}
 R_iT_{jl}&=\omega_g(v)\omega_g(w)b_i(r)b_j(r)b_l(r),\\
 R_jT_{il}&=\omega_g(v')\omega_g(w')b_i(r)b_j(r)b_l(r).
 \end{aligned}
\]
Hence the determinant using $b_i,b_j$ and $b_l$ vanishes.
If the label action is identity or exchange, every disjoint
pair stays disjoint, so the signs on the two slots factor
by \eqref{eq:smallphase}. The displayed coordinates then
factor as well. This proves failure of \eqref{eq:probe35}
throughout the orbit, without any assumption on the other
coordinates when $n>4$.

Finally, for $n=4$ these rows with the unit give a full basis.
Gates with identity or exchange label action act by separate
signs and possibly interchange on the two sets of coordinates.
They preserve the absolute covariance determinant, since
the covariance matrix changes by row and column signs and
possibly transpose. In particular it vanishes on their images
of $r\otimes r$. The two mixing matrices differ by exchange and both square to
the identity.
Consequently any two images of $r\otimes r$ obtained by mixing
differ by a gate preserving the absolute determinant. This
excludes \eqref{eq:covtest} and completes the proof.
\end{proof}

\section{A finite orbit on seven symbols}\label{sec:seven}

\begin{theorem}[Sharpness in dimension seven]\label{thm:detseven38}
There is a theory satisfying $\LT$ with a generator $A$ such that
$\dim_{\mathbb R} V_A=7$. One orbit on $A^2$ has exactly 392
members, contains all 196 pure products and passes the determinant
test \eqref{eq:probe35}. The elementary cone is not a full complex
matrix cone, and the orbit omits some pure states of $A^2$.
\end{theorem}

We construct a system with fourteen pure states. Affine permutations
of two seven-valued variables will provide the witnesses for the
determinants. The main issue is to prove that conditioning on any
number of other systems introduces no further local pure states.

\subsection{Preparations and operations on every power}

Use $K=\mathbb F_7$ and the characters
$\chi_j(x)=\exp(2\pi\mathrm i\,jx/7)$. For a probability vector $w$
write $\widehat w(j)=\sum_x w(x)\chi_j(x)$. Define $P$ by the
coefficients $\widehat P(j)=m_j$ with
\begin{equation}\label{eq:sevenmoments}
 s=10^{-12},\qquad m_0=1,\qquad
 (m_1,m_2,m_3)=s(1+\mathrm i,2+\mathrm i,3+2\mathrm i),\qquad
 m_{-j}=\overline{m_j}.
\end{equation}
Fourier inversion gives a strictly positive probability vector
since $\sum_{j\ne0}|m_j|\le24s<1$. Put
\[
 P_b^\epsilon(x)=P\big(\epsilon(x-b)\big),\qquad
 b\in K,\quad \epsilon=\pm1,\qquad
 \mathcal D=\operatorname{conv}\{P_b^\epsilon\}.
\]

The systems are the powers $A^h$ with real array spaces on $K^h$,
including the scalar space for $h=0$. Give each output index sign
$+1$ and each input index sign $-1$. Generate networks by tensoring
the following nonnegative arrays, permuting indices with their signs,
and contracting opposite signs by identifying the two indices and
summing over their common value.
\begin{enumerate}
\item Use each $P_b^\epsilon$ with one index of either sign.
\item Use the graphs $\mathbf 1_{y=Gx+a}$ from $h$ inputs to $h$
outputs, where $a\in K^h$ and $G^{\mathsf T}G=I$ over $K$.
\item Let $W\subset K^4$ be spanned by $(1,0,3,2)$ and $(0,1,-2,3)$.
Use the uniform distributions on its cosets as preparations and
the coset indicators as effects.
\end{enumerate}
Include the empty network and take the closed convex cone of network
arrays at each input and output type. States are the preparation
arrays of total mass one. Allow all finite families of arrays in the
corresponding cone with column-stochastic sum as instruments.

Contractions preserve the cones by multilinearity and continuity.
Consequently each branch acts on states even in the presence of any
reference system. Sequential and parallel composition, randomization,
coarse-graining and conditioning on an earlier outcome preserve the
instrument rule. For instance, for a first instrument $(T_i)$ and
subsequent instruments $(S_{j|i})_j$, summing $S_{j|i}T_i$ first
over $j$ preserves the column masses of $T_i$. The affine graphs
include the identity, wire permutations and inverses. The cosets
give perfectly distinguishable flags on $A^4$, since their
indicators sum to the deterministic effect and each normalized
coset preparation triggers just its own outcome.

The sum over $b$ of $P_b^+$ is the all-ones vector. The translates
span the local array space by the nonvanishing of every $m_j$. Thus
products of preparations and of outcomes span at every width.
In fact every array $T$ in the cone from $X$ to $Y$ is a positive
multiple of a physical branch, allowing also the zero branch. The
product translates are a basis of effects summing to $u_X$.
Consequently $u_X-\epsilon u_YT$ has positive coefficients in that
basis for sufficiently small $\epsilon>0$. With any preparation
$\tau$ on $Y$, the branch $\tau(u_X-\epsilon u_YT)$ completes
$\epsilon T$ to an instrument.

The state cones are pointed and generating, with compact normalized
bases and unique deterministic row given by total mass. Isolated
statistics determine a matrix and hence its action with any spectator,
which gives $\LT$. Each reversible matrix and its inverse are
stochastic on the ambient simplex, so it permutes the vertices of
that simplex. In particular the reversible closure is finite at
every width. All probabilities in this example admit a classical
stochastic realization. The obstruction concerns equality with
full matrix cones. It makes no claim about the impossibility of
a simulation by diagonal quantum states and measurements.

\subsection{A bound for intersecting families}

Let $\nu_p$ be the law of a subset formed by independent inclusion
with probability $p$. A family is intersecting if any two of its
members meet, including a member paired with itself. We give the
estimate needed for the networks below. For related product-measure
bounds see \cite{fishburn,friedgut38}. Throughout this construction set
\[
      \rho=32s,\qquad p=7\rho,\qquad c=1/2048.
\]

\begin{lemma}[A distinguished position]\label{lem:sevenbias}
Every intersecting family has $\nu_p$-probability at most $p$.
If an increasing intersecting family has probability at least $cp$,
then its probability conditional on including some particular
position exceeds $1/2100$.
\end{lemma}
\begin{proof}
Write $f$ for the indicator, $q=\mathbb E f$ and $r=p/(1-p)$.
Couple two subsets independently across positions, using joint
inclusion bits $(1,0),(0,1),(0,0)$ with probabilities $p,p,1-2p$.
Each marginal has law $\nu_p$, and the sets are disjoint. At one
position the centered, normalized bits have correlation $-r$.
Expand $f$ in the orthonormal product basis built from $1$ and
$(X_i-p)/\sqrt{p(1-p)}$, where $X_i$ denotes inclusion. If $W_j$
is the sum of the squared coefficients of degree $j$, independence
and intersection give
\[
 0=q^2+\sum_{j\ge1}(-r)^jW_j,\qquad
 \sum_{j\ge1}W_j=q-q^2.
\]
Thus $q^2\le r(q-q^2)$, giving $q\le p$. Also
$q^2\le rW_1+r^3q$, so $W_1>0$ when $q\ge cp$.

For an increasing family set
$d_i=\mathbb E[f\mid X_i=1]-\mathbb E[f\mid X_i=0]\ge0$,
$d=\max_i d_i$. The linear component $L=\sum_i d_i(X_i-p)$
has $\mathbb E fL=\mathbb E L^2=W_1$. Its square satisfies
\[
 L^2=W_1+(1-2p)\sum_i d_i^2(X_i-p)+U_2,\qquad
 \|U_2\|_2^2=4p^2(1-p)^2\sum_{i<j}d_i^2d_j^2\le 2W_1^2.
\]
Multiplying by $f$, using $\mathbb E f(X_i-p)=p(1-p)d_i$ and
applying Cauchy--Schwarz gives
\[
 W_1^2/q\le \mathbb E fL^2\le(q+d+\sqrt{2q})W_1 .
\]
It follows that $d\ge(q-r^3)/r-q-\sqrt{2q}$. This bound increases
for $q\ge cp$, since $(1/r-1)\sqrt{2cp}>1$. At $cp$ it exceeds
$1/2100$, as $cp/r=c(1-p)$ and $r^2+cp+\sqrt{2cp}<10^{-6}$.
The conditional probability at a maximizing position is at least $d$.
\end{proof}

\subsection{The local cone after arbitrary conditioning}

\begin{lemma}[The one-wire state space]\label{lem:seven38}
The normalized one-wire base of the network theory is $\mathcal D$,
with precisely the fourteen vertices $P_b^\epsilon$.
\end{lemma}
\begin{proof}
Write $U$ for the uniform distribution on $K$. We will use
\begin{equation}\label{eq:sevenball}
    \sum_{j\ne0}\frac{|\widehat w(j)|}{|m_j|}\le1
           \quad\Longrightarrow\quad w\in\mathcal D .
\end{equation}
Indeed the mixture weights of the translates $P_b^+$ have Fourier
coefficients $\widehat w(j)/m_j$ with constant coefficient one.
By conjugate symmetry and inversion these weights are real, and
the bound makes them nonnegative.

\emph{Affine constraints.}
Consider any nonzero preparation network with one output before
taking mixtures or closure. Cut off the $N$ single-index arrays,
retaining one free index per cut in addition to the output $0$.
An identity graph can be inserted on any bare wire. The remaining
array is proportional to an affine indicator, since the underlying
affine equations project with equal fiber sizes. Let $L$ be the
direction of this affine space. With signs $\sigma_j$ on the
remaining indices, $\sigma_0=1$, we have
\[
 L=L^\perp,\qquad
 \langle v,w\rangle=\sum_{j=0}^{N}\sigma_j v_jw_j
                       \quad\text{over }K .
\]
To see this, set all offsets in the hard constraints to zero.
The new array is a positive multiple of $\mathbf1_L$. Each graph
direction is self-orthogonal of half the ambient dimension by
$G^{\mathsf T}G=I$. The same holds for $W$ by the two spanning
vectors. The homogeneous indicators are therefore fixed under the
tensor product of signed Fourier matrices
$(7^{-1/2}\chi_a(\sigma_j x))_{a,x}$. Contracting opposite signs
preserves this identity since the two matrices are conjugate and
unitary. The transform of $\mathbf1_L$ has support exactly $L^\perp$,
which proves the claim.

\emph{Random pins.}
Every removed terminal has the form $(1-\rho)U+\rho R$ with
$R$ a probability vector, by $\sum_{j\ne0}|m_j|\le24s\le\rho$.
Expand any collection of terminals, recording as $S$ the set
where $\rho R$ is chosen. At each such position expand $R$ into
point masses, called pins. Weight each term by its total mass
including its expansion coefficient and normalize to a probability
law. Under this law $S$ is stochastically dominated by $\nu_p$.
In fact, conditional on the choices elsewhere, the selection odds
at a position are at most $7\rho/(1-\rho)$ since $R\le7U$
pointwise and all arrays are nonnegative. The corresponding
probability is at most $7\rho/(1+6\rho)\le p$. This bound persists
on revealing fewer choices, so successive sampling with independent
uniform random numbers gives the coupling by inclusion. It also
works when one terminal is left unexpanded.

Expand all terminals first. Let $\mathcal E$ consist of sets $S$
for which some $v\in L$ has $v_0=1$ and support in $\{0\}\cup S$.
This is exactly the condition that fixing these positions determines
the output on a consistent fiber. Indeed an equation expressing the
output through the pinned coordinates corresponds to a vector of
$L^\perp=L$ with the indicated support, with signs included in the
coefficients. Conversely an output constant on each fiber factors
affinely through the pinned coordinates. The output given the pins
is therefore a point mass on $\mathcal E$ and uniform otherwise,
by the equal fiber sizes of an affine map to $K$.
The family is increasing and intersecting, since witnesses for
disjoint sets would have inner product one. If
$\nu_p(\mathcal E)<cp$, every nonconstant output Fourier coefficient
has modulus at most $cp$. Now \eqref{eq:sevenball} applies since
$|m_j|\ge s$ and $6cp/s<1$.

\emph{One distinguished terminal.}
In the other case, choose $i$ by Lemma~\ref{lem:sevenbias}.
Expand all terminals except $i$. For a set $S$ of the remaining
positions put
\[
 D(S)=\{(v_0,v_i): v\in L,\ 
        \operatorname{supp}v\subseteq\{0,i\}\cup S\}.
\]
As above, this gives all linear parts of equations on the two
free coordinates after fixing the pins, using the sign $\sigma_i$
on the second coordinate. The event $S\cup\{i\}\in\mathcal E$
is the union over $t\in K$ of the events $(1,t)\in D(S)$.
Each is intersecting unless $1+\sigma_i t^2=0$. Since $-1$ is
a nonsquare in $K$, the only possible exceptions have $\sigma_i=-1$
and $t=\pm1$. By Lemma~\ref{lem:sevenbias} there must be such an
exception, and for one choice of $t$ the event
$\mathcal A=\{S:(1,t)\in D(S)\}$ satisfies
\[
       \nu_p(\mathcal A)>(1/2100-7p)/2>1/5000 .
\]
Here and below $\nu_p$ refers to positions other than $i$.

Let $\mathcal B$ be the event that $D(S)$ contains a vector outside
$K(1,t)$. Both events are increasing. Every member of $\mathcal B$
meets every member of $\mathcal A$, since the line $K(1,t)$ is
its own signed orthogonal complement in two dimensions. Disjoint
supports elsewhere would violate orthogonality in $L$.
Consequently, with $D=\nu_p(\mathcal A^c)$ and $k=10^6$,
\[
  \nu_p(\mathcal B)\le\nu_{1-p}(\mathcal A^c)
                   \le D^k\le10^{-20}D .
\]
For the first inequality take complements of sets in $\mathcal B$.
For the second, the union of $k$ independent $\nu_p$-sets has
inclusion probability $1-(1-p)^k\le1-p$, since
$(1-p)^k\ge1-kp\ge p$. If the union misses the increasing event
$\mathcal A$, each constituent misses it. Finally
$D^{k-1}\le(1-1/5000)^{k-1}<10^{-20}$.
Under the mass-weighted law with $i$ left unexpanded, domination
applies to the increasing event $\mathcal B$ and in the reverse
direction to the decreasing event $\mathcal A^c$. Thus
\[
 \Pr(\mathcal B)\le\nu_p(\mathcal B)
 \le10^{-20}\nu_p(\mathcal A^c)
 \le10^{-20}\Pr(\mathcal A^c).
\]

On $\mathcal A\setminus\mathcal B$ the two free coordinates satisfy
precisely $x_0-tx_i=b$ for some $b$. The projected fiber is uniform
before inserting the terminal at $i$. Its insertion produces a
translate or reflected translate of that terminal, in $\mathcal D$.
On $\mathcal A^c\cap\mathcal B^c$ there is no equation, and the output
is uniform. Remove the contributions on $\mathcal A\setminus\mathcal B$.
In the residual mixture, if nonempty, the fraction from $\mathcal B$
is at most $10^{-20}$ since the residual event contains $\mathcal A^c$.
Every nonconstant coefficient of the normalized residual has modulus
at most $10^{-20}$, so \eqref{eq:sevenball} applies by $6\cdot10^{-20}<s$.
This proves the assertion for each network, hence for mixtures and
limits by closedness of the cone over $\mathcal D$.

All listed points are available. A nonzero translation cannot fix
$P$ since $m_1\ne0$. A translated reflection fixing $P$ would make
$m_1/\overline{m_1}=\mathrm i$ a seventh root of unity.
Thus the fourteen points are distinct. Equal Euclidean norms make
each extreme in their convex hull.
\end{proof}

\subsection{The full reversible group and the size of the orbit}

The affine graphs used to generate the networks give enough
determinant witnesses. To count the orbit we must also rule out
extra permutations from contractions, randomization and closure.

\begin{lemma}[Reversible permutations]\label{lem:permgp}
For every $h\ge1$ the reversible group on $A^h$ consists precisely
of the maps $x\mapsto Gx+a$ with $G^{\mathsf T}G=I$ over $K$.
\end{lemma}
\begin{proof}
Fix a permutation $f$ of $K^h$ outside this group, and write
$\Gamma_f$ for its graph on the $2h$ external ports $J$.
Take a nonzero network with $h$ input and $h$ output indices.
Normalize its array by its total sum over all external indices.
As in Lemma~\ref{lem:seven38}, cut the one-index terminals, keeping
the external ports free. The signed Fourier argument applies with
these $2h$ ports in place of one. The affine relation on the
external and cut ports has self-dual direction $L$. Expand all
terminals into uniform factors and pins. For a pin set $S$, the
external array at any consistent assignment of the pins is
uniform after normalization on a translate of
\[
 U_S=\operatorname{pr}_J\{v\in L:v|_S=0\}.
\]
Using the signed form on the external space, we have
\[
 U_S^\perp=\operatorname{pr}_J
      \{v\in L:\operatorname{supp}v\subseteq J\cup S\}.
\]
Indeed the extension by zeros of an annihilator of $U_S$ lies in
$(L\cap\{v:v|_S=0\})^\perp=L+\{w:\operatorname{supp}w\subseteq S\}$.
This gives both inclusions.

Let $\mathcal E_f$ consist of sets $S$ for which some translate
of $U_S$ lies in $\Gamma_f$. It is increasing as $U_S$ shrinks
when pins are added. If $S,T\in\mathcal E_f$ were disjoint,
then $U_S^\perp\subseteq U_T$. Each space $U_S,U_T$ has dimension
at most $h$ by the size of the graph. The inclusion gives
$2h-\dim U_S\le\dim U_T$, so both have dimension $h$.
The two translates then equal the entire graph. They have the same
direction, which must be self-dual. An affine graph of a permutation
has direction $\{(x,Gx):x\in K^h\}$ for an invertible $G$.
Self-orthogonality gives $G^{\mathsf T}G=I$, a contradiction.

Thus $\mathcal E_f$ is intersecting and has mass at most $p$
under the pin law, by domination and Lemma~\ref{lem:sevenbias}.
Outside it at least one point of a uniform affine fiber on the
external ports lies off the graph. Its mass is at least $7^{-2h}$.
Thus before normalization every network array $T$ satisfies
\[
 \sum_{y\ne f(x)}T_{yx}\ \ge\
       (1-p)7^{-2h}\sum_{x,y}T_{yx},
\]
where the first sum runs over all pairs off the graph.
The coefficient is independent of network size. Positive sums
and limits preserve the inequality, which excludes the permutation
matrix of $f$. All affine orthogonal permutations and their inverses are
present by construction.
\end{proof}

\paragraph{Counting the states on the pair.}
Over $K$, the unit vectors for the two-dimensional dot product
are the four signed axes and the four vectors $(\pm2,\pm2)$.
Each has two perpendicular unit vectors. Hence there are
$16\cdot49=784$ affine orthogonal transformations. For a matrix
with no zero entry, both marginal Fourier coefficients at frequency
one of the image of $P\otimes P$ have modulus at most $16s^2$,
less than $|m_1|$. The other matrices are signed permutations.
Since the fourteen translates and reflected translates of $P$
are distinct, the stabilizer of $P\otimes P$ consists only of
identity and exchange. Its orbit therefore has $784/2=392$
members, including all $14^2$ pure products.

\paragraph{Failure of pair transitivity.}
Prepare the uniform state on $W$, use the effect $P$ on its third
wire, discard the fourth and condition on success. The third index
is uniform, so success has probability $1/7$. The resulting
pair distribution is $z(x,y)=P(3x-2y)/7$, with expectation $m_1$
for the character $\chi_3\otimes\chi_{-2}$. Every image of
$P\otimes P$ has expectation of modulus at most $16s^2$ there.
Indeed the squared norm of $(3,-2)$ is $6$ in $K$, a nonsquare.
It is preserved by the transposed orthogonal action, so the two
transformed frequencies are both nonzero. Translations change
only the phase. By the triangle inequality this bound holds on
the convex hull of the orbit. The state $z$ lies outside that
hull, so at least one extreme point of the pair base lies outside
the orbit. This shows explicitly where the transitivity assumption
of \cite{ranktest} fails.

\subsection{A certificate for every determinant}

\begin{proof}[Proof of Theorem~\ref{thm:detseven38}]
Since seven is not a square, the one-wire cone cannot be a complex
matrix cone. Independent translations and reflections put every
pure product in the orbit of $P\otimes P$ by Lemma~\ref{lem:seven38}.
Products of the vertices are pure because conditioning on a local
outcome preserves a pure opposite marginal, and products of effects
separate states. Lemma~\ref{lem:permgp} and the count above give
the specified orbit size and the failure of transitivity. It remains
to prove the determinant assertion.

For each $\sigma,\tau\in\{1,-1\}$ the matrix
\[
 \begin{pmatrix}2\sigma&2\tau\\2\sigma&-2\tau\end{pmatrix}
\]
is orthogonal over $K$ since $8=1$ there. For its output on
$P\otimes P$, let $r_i$ be the mean of $\chi_i$ on the first
wire and $T_{ik}$ that of $\chi_i\otimes\chi_k$. Thus
\begin{equation}\label{eq:detseven38}
      r_i=m_{2\sigma i}m_{2\tau i},\qquad
      T_{ik}=m_{2\sigma(i+k)}m_{2\tau(i-k)}.
\end{equation}

Suppose the determinant vanished throughout this orbit for independent
rows $a,b$ and a nonconstant $c$. Expand in characters, e.g.\
$a=\sum_i a_i\chi_i$, and put $M_{ij}=a_i b_j-a_j b_i$. Choose
$k\ne0$ with $c_k\ne0$. Under translation by $(x,y)$ the expectations
$r_i,T_{ik}$ acquire factors $\chi_i(x),\chi_i(x)\chi_k(y)$,
respectively. In the translated determinant take the coefficient of
$\chi_l(x)\chi_k(y)$, divide by $c_k$ and pair the two orders
of each distinct pair. For each $l\in K$ this yields
\begin{equation}\label{eq:detblock38}
 \sum_{\substack{0\le i<j\le6\\i+j=l\ \mathrm{in}\ K}}
     M_{ij}\big(r_iT_{jk}-r_jT_{ik}\big)=0
           \qquad(\sigma,\tau=\pm1).
\end{equation}
Each block has one row for each of the four sign choices and
three columns, since only the pair $i=j=l/2$ is omitted from the
four unordered pairs of sum $l$.

The table gives a certificate for these $4\times3$ blocks.
Order the rows by $(++),(+-),(-+),(--)$ and the columns
lexicographically by $(i,j)$. Reduce in $\mathbb F_{109}$ using
$\mathrm i\mapsto33$ and $s\mapsto38$. This is a homomorphism on
the coefficient ring $\mathbb Z[\mathrm i,1/10]$ since
$33^2=-1$ and $38\cdot10^{12}=1$ in that field.
\begin{center}\small
\begin{tabular}{@{}lrll@{}}
\toprule
Condition & Blocks & Selected minors in each block & Product mod $109$\\
\midrule
$l\notin\{0,k,-k\}$ & 24 & Rows $1,2,4$, all columns & $48$\\
$l=k$ or $l=-k$     & 12 & Rows $1,4$, every pair of columns & $5$\\
$l=0$               &  6 & Row $1$, each single column & $29$\\
\bottomrule
\end{tabular}
\end{center}
The last column multiplies the indicated minors across all blocks in
its class for $k=1,\ldots,6$, by substitution of
\eqref{eq:sevenmoments} and \eqref{eq:detseven38}. Every selected
minor is therefore nonzero in characteristic zero. The calculation
uses $24+3\cdot12+3\cdot6=78$ minors. Only the matrix entries are
reduced. We solve for $M_{ij}$ over $\mathbb C$, so the scores
themselves require no arithmetic restriction.

The first class forces $M_{ij}=0$ unless $i+j\in\{0,k,-k\}$.
In a block with $l=\pm k$ every pair of columns is independent,
so a nonzero solution would have all three entries nonzero,
including $M_{0,l}$ and $M_{-2l,3l}$ up to signs. But the
identity for minors gives
\[
 M_{0,l}M_{-2l,3l}
 =M_{0,-2l}M_{l,3l}-M_{0,3l}M_{l,-2l}=0,
\]
since $-2l,3l\notin\{0,k,-k\}$. Only opposite pairs can remain.
Two nonzero opposite pairs give a nonsingular principal submatrix
of order four, impossible since $M$ has rank at most two. A single
nonzero pair is excluded by the $l=0$ calculation. Hence $M=0$,
contrary to independence.
\end{proof}

\section{Why a spanning list of pure products does not suffice}\label{sec:coverage}

In dimension four the two covariance witnesses in \eqref{eq:covtest}
can lie in an orbit containing a basis of pure products even when the
pair cone is nonquantum. The number of additional products in the
orbit can be arbitrarily large.

\begin{proposition}[Finite lists and two covariance determinants]\label{prop:finite48}
For every integer $M\ge4$ divisible by four there is a theory satisfying
$\LT$ with a generator $A$ of real dimension four and a spanning set
$S$ of $2M$ pure states of $A$. One reversible orbit on $A^2$ contains
$S\otimes S=\{p\otimes q:p,q\in S\}$ and two states satisfying
\eqref{eq:covtest}. In particular it contains all sixteen products
of a basis of four pure states. The orbit has $4M^3$ elements, and
the pair cone is not linearly isomorphic to the positive semidefinite
cone of complex matrices of order four.
\end{proposition}

\begingroup
\def\D{\mathcal D}
\def\ket#1{\lvert #1\rangle}
\def\bra#1{\langle #1\rvert}
\def\diag{\operatorname{diag}}
\begin{proof}
\emph{State spaces and experiments.}
Let $\gamma=1/2$ and let $\D$ be the qubit dephasing channel that
multiplies off-diagonal entries by $\gamma$. The types are the powers
$A^j$, including the trivial type. Use Hermitian matrix spaces of order
$2^j$, trace normalization and ordinary tensor coordinates. For $j\ge1$
allow every preparation in
\[
  \Omega_j=\{\rho\succeq0:\ \Tr\rho=1,\quad
     \D_a^{-1}\rho\succeq0\ \text{for each }1\le a\le j\},
\]
where $\D_a$ acts on wire $a$. Each defining inequality uses the inverse on just one
wire. No physical inverse dephasing is required. These compact convex bases have the maximally mixed state
in their relative interior and span the full spaces, since all
positivity conditions there are strict. For a product the inverse
acts only on the block containing the tested wire.

Use wire permutations, individual bit flips and diagonal unitaries
whose entries are $M$th roots of unity at any width. Allow discards
and the destructive one-wire measurements with effects
\[
       (I\pm Z)/2,\qquad (I\pm X/2)/2,\qquad (I\pm Y/2)/2 ,
\]
where $X,Y,Z$ are the Pauli matrices. Form finite circuits with
classical randomization, conditioning and coarse-graining. Each
unitary conjugation commutes with the inverse dephasings up to
permutation of the wires. Indeed each inverse multiplies a matrix
entry according as its two bit labels at that wire agree or differ.
Every destructive outcome is a positive contraction with an effect
on its measured wire and commutes with each surviving inverse.
This proves closure on arbitrary extensions, including normalization
of each nonzero output. The trace gives the unique deterministic
effect, and the $Z$ measurement distinguishes the two computational
basis states. Product effects span. All circuits are completely
positive in the ambient coordinates, so equality of isolated channel
statistics fixes the linear maps and hence their actions on
extensions. This proves $\LT$.

\emph{The product list.}
For $\sigma=(X,Y,Z)$ put $p_v=\D((I+v\cdot\sigma)/2)$. The one-wire
base is the invertible image of the Bloch ball, so $p_v$ is pure
when $\|v\|=1$. Start at $v=(1,1,1)/\sqrt3$. The local orbit of
$p_v$ under $\diag(1,e^{2\pi i/M})$ and $X$ consists of $M$ states
on each of the two latitudes $v_3=\pm 1/\sqrt3$. Call this set $S$.
Since $4$ divides $M$, the set contains the four states with
vectors $(s_1,s_2,s_3)/\sqrt3$ for $s_a=\pm1$ and $s_1s_2s_3=1$.
They are linearly independent by affine independence of the
tetrahedron and invertibility of $\D$. Independent local gates
put all of $S\otimes S$ in the orbit of $p_v\otimes p_v$.
These products are pure, since any decomposition fixes both pure
marginals in each term and conditioning then fixes all product
statistics.

\emph{The two witnesses.}
Apply $U_\theta=\diag(1,1,1,e^{i\theta})$ at $\theta=\pi,\pi/2$
to $p_v\otimes p_v$. For the covariance matrices $K_\theta$ take
the Pauli scores, which are linear combinations of the allowed
outcomes. The gate commutes with $\D\otimes\D$. Write the local
state before dephasing as $\alpha\ket0+\beta\ket1$. Twice the
absolute determinant of the joint coefficient matrix after the
gate and before dephasing is
\[
 c=2|\alpha\beta|^2|e^{i\theta}-1|
   =(1-v_3^2)|\sin(\theta/2)|.
\]
In Schmidt coordinates the vector is
$\sqrt\lambda\ket{00}+\sqrt{1-\lambda}\ket{11}$, with
$c=2\sqrt{\lambda(1-\lambda)}$. Its Pauli covariance is
$\diag(c,-c,c^2)$ by direct evaluation. Changing local unitary
coordinates preserves the absolute determinant. Dephasing then
multiplies the covariance on both sides by $\diag(\gamma,\gamma,1)$.
Consequently
\[
    |\det K_\theta|=\gamma^4 c^4,\qquad
    |\det K_\pi|=\frac1{81},\qquad
    |\det K_{\pi/2}|=\frac1{324}.
\]

\emph{A dual face of the pair cone.}
Set $\Phi=(\ket{00}+\ket{11})/\sqrt2$ and
$\tau=\D_1(\Phi\Phi^*)=\D_2(\Phi\Phi^*)$. Both inverse tests on
$\tau$ give $\Phi\Phi^*$, so $\tau\in\Omega_2$. For the trace
pairing, the face of the mathematical dual cone annihilating
$\tau$ contains
\[
    \D_a^{-1}\{H\succeq0:H\Phi=0\},\qquad a=1,2,
\]
by self-adjointness of each inverse. Each displayed cone spans
a space of dimension nine, and the two spans are distinct.
Indeed let $\Psi=(\ket{00}-\ket{11})/\sqrt2$ and
$Y_0=\ket{01}\Psi^*+\Psi\bra{01}$. Then $Y_0\Phi=0$, whereas
\[
       \bra{01}\D_2\D_1^{-1}(Y_0)\Phi
          =(\gamma-\gamma^{-1})/2\ne0 .
\]
Thus the face has dimension at least ten. In the complex matrix
cone of order four the analogous dual face at a nonzero matrix of
rank $r$ has dimension $(4-r)^2\le9$, since the dual positives
annihilating that matrix are supported on its kernel. A linear
cone isomorphism preserves this face dimension.

\emph{All reversible circuits.}
A physical inverse is an inverse on the ambient matrix space by
spanning. Both channels are trace preserving and completely positive.
If $A_i,B_j$ are their respective Kraus matrices, all $B_jA_i$
are scalar identities by the rank-one Choi matrix of the identity
channel. A nonzero product fixes an invertible $B_j$, so all $A_i$
are proportional. The original channel is unitary conjugation.

Fix a nonzero leaf of a circuit for this channel. Once the classical
record, including random choices, is fixed, preparations may be moved to the start and destructive
measurements to the end, since the measured wires do not reappear.
The intervening unitary permutes the wires, flips individual bits
and multiplies computational basis vectors by $M$th roots of unity.
Every nonzero completely positive summand of the leaf is proportional
to the channel, again by Choi rank one. These decompositions can be
made algebraically. For each weak effect $E$ take the summand $I/4$
in $E=I/4+(E-I/4)$. For $m$ weak effects the new joint effect
dominates $4^{-m}$ times the old joint effect, since $I/4\succeq E/4$
on each weak slot. Hence the selected branch remains nonzero.
Resolve the ancillary input into pure components
and refine discards and the selected weak effects in the computational
basis. Some refined Kraus matrix is nonzero and hence proportional
to a unitary.

If a data wire were measured in this refinement, one value of its
input bit would give zero columns. Therefore every data wire
survives. There are as many outputs as inputs, so the final
record fixes every ancillary input bit. Even for an entangled
ancillary input its amplitude is a common scalar, leaving only permutations, bit flips and diagonal phases.
These gates form a finite group and all are available. The
reversible closure on the pair has $2\cdot 2^2 M^3$ elements
after removal of the global phase. The unequal local diagonal
probabilities of $p_v\otimes p_v$ exclude all flips in its
stabilizer. All entries are nonzero, excluding nonconstant
phases. Only the identity and swap remain, giving the claimed
orbit size.
\end{proof}
\endgroup

The full set of one-wire pure states is an ellipsoid surface.
The finite orbits above omit pure products for every $M$, even
though the local lists have unbounded cardinality across the family.

\Needspace{24\baselineskip}
\section{Conclusion}

The crucial distinction in dimension four is between a nonzero
covariance volume and a change of nonzero volume along the same
orbit. The stabilizer example of \cite[Sec.~5]{orbit} already
gives an invertible Bell covariance $\operatorname{diag}(1,-1,1)$
on a finite orbit covering all pure products, with an octahedral
local base. Proposition~\ref{prop:exclude} shows that in every finite
case allowed by the hypotheses all nonzero volumes must agree. The
two-volume comparison therefore detects enough dynamics to apply
the infinite-orbit reconstruction theorem.

The family of two-by-two determinants asks a different question.
It tests all two-dimensional score subspaces against each nonconstant
probe, allowing the state to depend on the subspace and the probe.
The first finite exception occurs in real state-span dimension
seven. The example has fourteen local pure states even after closing
all experiments under conditioning. Its 392-state orbit is a proper
subset of the pure states on the pair. In both positive results the
coverage of pure products plays a separate role. As the dephasing
construction shows, knowing every product of two members of a large
spanning list can leave the composite cone undetermined.

\Needspace{13\baselineskip}
\paragraph{Reproducible calculations.}
The source includes a Python 3 script using SymPy, in comments between
\texttt{BEGIN CHECKS} and \texttt{END CHECKS} after the end of the
document. Remove the initial percent sign and space from each line
between the markers and run with assertions enabled. The script
checks the qubit volumes, the four-element field calculations,
the numerical bounds in the network proof, the selected
minors of all 42 Fourier blocks, and the two dephased covariances
and dual subspaces. A second calculation in $\mathbb F_{337}$
uses primitive fourth and seventh roots, inverts the one-wire
Fourier transform, applies the permutations to arrays and rechecks
the 78 minors. It also counts the distinct reduced arrays. The
script separately enumerates the $M=4$ dephasing orbit. The
arbitrary-width and arbitrary-$M$ statements use the arguments in
Sections~\ref{sec:seven} and \ref{sec:coverage}.

\paragraph{AI use disclosure.}
ChatGPT (OpenAI) assisted with mathematical arguments, examples,
literature searches, drafting, verification code and \LaTeX{} preparation.

\begingroup
\small
\raggedright

\endgroup
\end{document}